\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153E56}
\definecolor{accent}{HTML}{006568}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={Gaussian limits and exceptional sets in QuickMergesort},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\pos}[1]{\left(#1\right)_+}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{\bfseries\color{ink}Gaussian limits and exceptional sets\\in QuickMergesort}
\author{Christopher D. Long}
\date{December 8, 2026}
\begin{document}
\maketitle

\begin{abstract}
We study comparison counts in QuickMergesort with independent merge calls
and a fresh median sample of size asymptotic to $d m^\beta$ at recursive
size $m$, where $0<\beta<1$. We allow a partition and selection cost of $m+\lambda d m^\beta$ up to
an error of conditional root mean square $o(\sqrt m)$.
For top-down merging and
$n=\lfloor 2^p t\rfloor$, $1\le t<2$, we characterize the existence of
a deterministic centering giving a Gaussian limit on the square-root
scale. The criterion is that $2^{2\beta j/(1-\beta)}$ times the distance
from $t$ to the nearest multiple of $2^{-j}$ tends to infinity.
The exceptional set has Hausdorff dimension
$\min\{1,(1-\beta)/(2\beta)\}$. At dyadic mantissas we obtain a
non-Gaussian limit on scale $n^{1-\beta/2}$. For queue merging only
the power-of-two mantissa is exceptional. With square-root samples,
the transition to Gaussian fluctuations occurs at distance of order
$n^{5/6}$ from a power of two. We derive the transition law by following
the recursion depths at which the random split crosses a slope jump
of the external mean.
\end{abstract}

\section{The role of input size}

Take a median of about $\sqrt n$ sampled keys, partition the input,
sort one side by Mergesort and repeat on the other side. How much does
the total number of comparisons fluctuate? For both merge rules studied
here the variance has order $n^{3/2}$ at powers of two. Along the sizes
$\lfloor 2^p(4/3)\rfloor$ it has order $n$ and the centered cost is
asymptotically normal. At $\lfloor 2^p(3/2)\rfloor$ the two rules differ.
Top-down merging gives the larger order, while queue merging gives the
normal limit. These statements concern the comparison model below.

The mechanism is visible in a single split. Suppose the mean cost of
the external sort is approximated by a function $F$ with
$F(2u)=2F(u)+2u$. Splitting $m$ items almost in half and paying about
$m$ comparisons for the partition cancels the leading terms. An imbalance
$w$ leaves the second difference
\[
 D(m,w)=F(m/2+w)+F(m/2-w)-2F(m/2).
\]
A slope jump at the center contributes its size times $w$. A jump at
distance greater than $w$ contributes nothing. For top-down merging the
jumps are dense, so their cumulative size near the center matters even
when the center is a point of differentiability.

\paragraph{Prior work.}
Edelkamp and Wei\ss{} introduced QuickXsort as a general sorting
scheme~\cite{Quick}. Edelkamp, Wei\ss{} and Wild~\cite{EWW} developed
its analysis with pivot sampling. Their Theorem~4.1 transfers mean
costs with a constant linear coefficient for growing samples.
Corollary~5.1 uses bounds on the oscillating linear term of Mergesort.
Here we retain the dependence on input size down to the fluctuation scale.

Ischebeck, Lesny and Neininger~\cite{ILN} obtained a family of limit
laws indexed by logarithmic phase for fixed samples and half buffer
(Theorem~6). In their Remark~2 they report having considered growing
samples with exponents through $1/2$ and describe plans for a full
version. Our analysis concerns growing samples throughout $(0,1)$.
It gives a criterion allowing arbitrary deterministic centering and a
second limit law when the depths contributing most to $D$ move with $n$.

For ordinary top-down Mergesort, Flajolet and Golin~\cite[Theorems~4--6 and p.~690]{FG} studied
the periodic fluctuations of the mean and variance, the cusps of the
mean profile at every dyadic mantissa and the Gaussian limit.
See also Hwang~\cite{Hwang96,Hwang98} and the interpolation method
of Hwang, Janson and Tsai~\cite{HJT}. Golin and Sedgewick~\cite{GS}
introduced Queue-Mergesort, whose cost distribution was analyzed by
Chen, Hwang and Chen~\cite{CHC}. We derive the external facts used
below to make the slope masses, normalization and independence
requirements explicit.

\subsection{Comparison model}\label{sec:model}
Write $\lg=\log_2$ and let $\ln$ denote the natural logarithm.
There are $n$ distinct keys. Above a fixed cutoff, at each active size
$m$ choose the median of a fresh uniform subset of $k(m)$ keys, where
$k(m)\le m$ is deterministic and odd, with
\[
 k(m)\sim d m^\beta,\qquad d>0,\qquad 0<\beta<1.
\]
The pivot is removed. If the smaller side has at least $\alpha$ times
the size of the larger, sort the larger side externally and recurse on
the smaller. Otherwise interchange the roles. Here $0\le\alpha\le1$
is fixed, and ties can be broken deterministically. Write $R,S$ for
the recursive and external sizes, so $R+S=m-1$. Use the same external
rule throughout, either top-down or queue merging with ordinary linear
merges. The parameter $\alpha$ specifies a split rule. We make no
claim about auxiliary space.

There are two conditioning requirements. Given the history before a step,
including the current input and all earlier choices and costs, the
sample ranks form a uniform subset. Given the full chain of child sizes
through termination, the external comparison counts are independent
and each has its ordinary uniform-permutation law at the specified size.
Fresh sampling and independent random shuffles of the external inputs
realize these conditions. Shuffling takes no key comparisons. For a
particular implementation, verifying the pivot distribution alone
does not establish the second requirement.

Write $C_n$ for the total cost. In addition to the external and recursive
costs charge a partition and selection toll $P_m$ satisfying
\begin{equation}\label{eq:toll}
 P_m=m+\lambda d m^\beta+o_{L^2}(\sqrt m)
\end{equation}
for a constant $\lambda$. The remainder has conditional root mean square
$o(\sqrt m)$ uniformly over pre-step histories. It may depend on the
split. Costs at bounded sizes have uniformly bounded conditional second
moments, including the terminal cost. Charging only $m-1$ as in
\cite[eq.~(50)]{ILN} gives $\lambda=0$. Appendix~\ref{sec:selector}
gives an example with selection included and $\lambda=1/2$.
For $\beta>1/2$, a toll $m+\lambda k(m)$ with $\lambda\ne0$ need
not satisfy~\eqref{eq:toll}. Odd rounding of
$dm^\beta+m^\beta/\ln m$ illustrates why an asymptotic sample size
alone does not fix the centering.

\subsection{Main results}
Let $F$ be the real mean profile of the external sort defined in
Section~\ref{sec:external}, and let $V(t)>0$ be its continuous variance
coefficient on $1\le t\le2$, with $V(1)=V(2)$. Set
\[
 b=\beta/2,\qquad \gamma=1-b,\qquad
 B(n)=F(n)+\frac{\lambda d}{1-2^{-\beta}}n^\beta .
\]
Put $s=-1$ for $\alpha<1$ and $s=1$ for $\alpha=1$.
Convergence in $W_2$ means weak convergence with convergence of second
moments. We always let the exponent $p$ tend to infinity through integers.

\begin{theorem}[Gaussian criterion]\label{th:main}
Fix $1\le t<2$ and take $n=\lfloor 2^p t\rfloor$. For top-down merging
there exists a deterministic centering $a_n$ such that
$(C_n-a_n)/\sqrt n$ converges weakly to a Gaussian law along this
whole sequence if and only if
\begin{equation}\label{eq:grid}
 2^{\tau j}\dist(t,2^{-j}\Z)\longrightarrow\infty
 \quad(j\to\infty),\qquad \tau=\frac{2\beta}{1-\beta}.
\end{equation}
For queue merging the corresponding condition is $t\ne1$.
In each case, when the condition holds,
\[
 \frac{C_n-B(n)}{\sqrt n}\xrightarrow{W_2}N(0,V(t)),
 \qquad \E C_n=B(n)+o(\sqrt n).
\]
The same limit holds with exact-mean centering.
\end{theorem}

\begin{corollary}\label{cor:dimension}
For top-down merging the exceptional set is all of $[1,2)$ if
$\beta\le1/3$. For $\beta>1/3$ it has Lebesgue measure zero and
Hausdorff dimension $(1-\beta)/(2\beta)$. In this latter case its Hausdorff measure at
that dimension is infinite in every nonempty open subinterval of $(1,2)$.
\end{corollary}

For instance, $4/3$ is at distance $2^{-j}/3$ from the level-$j$ grid.
Every dyadic rational eventually has distance zero. Failure of
\eqref{eq:grid} concerns the full sequence and does not exclude a
Gaussian subsequence.

\begin{theorem}[Limit near a jump]\label{th:jump}
Let $(n-2^p t)/n^\gamma\to x\in\R$, where $1\le t<2$ is fixed and
$n\to\infty$. For independent standard normals $Z_i$, define
\[
 v_i=\frac{2^{-i\gamma}}{2\sqrt d}|Z_i|,\qquad
 e_0=x,\quad e_{i+1}=e_i/2+s v_i,\qquad
 K_s(x)=\sum_{i\ge0}(v_i-|e_i|/2)_+ .
\]
With $J(t)=F'_+(t)-F'_-(t)$,
\[
 \frac{C_n-B(n)}{n^\gamma}\xrightarrow{W_2} J(t)K_s(x).
\]
Here the error in~\eqref{eq:toll} may be relaxed to $o_{L^2}(m^\gamma)$.
At a positive jump the limit is non-Gaussian and
$\Var(C_n)\sim J(t)^2\Var(K_s(x))n^{2-\beta}$.
The positive jumps in $[1,2)$ occur at every dyadic rational for
top-down merging and only at $1$ for queue merging.
\end{theorem}

Theorem~\ref{thm:window} treats the intervening queue regime.
For $\beta=1/2$ the first split has width of order $n^{3/4}$, but
crossings at later depths affect the square-root scale out to
distances of order $n^{5/6}$ from a power of two.

\section{External merge costs and their slope jumps}\label{sec:external}

Write $M_m$ for the number of key comparisons made by the chosen external
sort on a uniform permutation of $m$ distinct keys, with $M_0=M_1=0$.
For the classical analyses of top-down merging see
\cite{FG,Hwang96,Hwang98} and the interpolation treatment in
\cite{HJT}. For queue merging see
\cite{GS,CHC}. We derive the facts we use, keeping track of the
slope changes of the mean on the original size scale.

\begin{lemma}\label{lem:external}
For each variant there is a continuous convex $F$ on $[0,\infty)$ with
$F(0)=0$ and a positive continuous $V$ on $[1,2]$ with $V(1)=V(2)$ such that
\[
 F(2u)=2F(u)+2u,\qquad
 \E M_m=F(m)+O(\lg(m+2)),\qquad \Var M_m=O(m).
\]
If $m\to\infty$ and $m/2^p\to t\in[1,2]$ for integer $p$, then
\[
 \frac{\Var M_m}{m}\longrightarrow V(t),\qquad
 \frac{M_m-\E M_m}{\sqrt m}\xrightarrow{W_2}\mathcal N(0,V(t)).
\]
On $(0,\infty)$ the distributional second derivative $\nu=F''$ is
purely atomic, with masses $J(y)=F'_+(y)-F'_-(y)$ satisfying $J(2y)=J(y)$.
For queue merging these are unit masses at the powers of two. For top-down
merging the atoms are all positive dyadic rationals, with
$J(2^j r)\asymp r^{-2}$ uniformly for $j\in\Z$ and odd positive integers $r$.
\end{lemma}

\begin{proof}
At a merge of lengths $a,b\ge1$ the cost is $a+b-T$, where $T$ is the
last run of a uniform binary word with these multiplicities. Indeed,
the word gives the child of origin of each key in sorted order. The words
over a fixed merge tree are independent, since choosing one word at each
node gives a bijection from the product of the word sets to permutations
of the leaves by recursive allocation of ranks. Symmetry of the $b+1$
gaps between and around the second child's letters, and conversely,
gives $\E T=a/(b+1)+b/(a+1)$. Both trees have child size ratio at most
two, as detailed below for the queue. Thus $\Pr(T\ge k)\le2(2/3)^k$
by sampling the last $k$ letters without replacement. All fixed centered
moments in absolute value are uniformly bounded. Write $v(m)$ for the
variance at a single merge of lengths $\lfloor m/2\rfloor,\lceil m/2\rceil$,
setting $v(0)=v(1)=0$.

\smallskip\noindent
\emph{Queue merging.}
The algorithm merges the first two lists and appends the result, starting
from singletons. Give the singletons indices $2m-1,\ldots,m$ in that order.
Before forming node $i$, for $i=m-1,\ldots,1$, the queue runs from
$2i+1$ down to $i+1$. Removing $2i+1,2i$ and appending $i$ proves this by
induction. The tree therefore has all levels full except possibly the last,
filled from the left in increasing index order. At each split the two
children have the same capacity at the last level of the subtree.
Expanding some of the leaves one further level increases either child's
leaf count by a factor between one and two, giving the ratio bound.

Put $p=\lfloor\lg m\rfloor$ for $m\ge1$. Summing the input lengths of
the merges counts each leaf once per ancestor. The leaves have depths
$p$ and $p+1$, with $2^{p+1}-m$ at depth $p$, giving total
$(p+2)m-2^{p+1}$. At most one node at each depth straddles the last-level
fill boundary, so only $O(\lg(m+2))$ subtrees are imperfect.
Perfect subtrees with $2s=2^{j+1}\le m$ leaves correspond exactly to
aligned blocks $[2si,2s(i+1))$ contained in $[m,2m)$, by the child index
rule. Their number is $m/(2s)+O(1)$.
At such a root $\E T=2s/(s+1)$ and $\Var T=v(2s)$. Summing over levels,
the $O(1)$ counting errors and the imperfect nodes cost $O(\lg(m+2))$
in either moment calculation. Extending the main sums past $2s=m$
costs $O(1)$ by geometric decay. Thus for $u>0$ we take
\begin{align*}
 A&=\sum_{j\ge0}\frac1{2^j+1},&
 F(u)&=(\lfloor\lg u\rfloor+2-A)u-2^{\lfloor\lg u\rfloor+1},\\
 V(t)&=\sigma_q^2=\sum_{j\ge0}\frac{v(2^{j+1})}{2^{j+1}},&
 \Var M_m&=m\sigma_q^2+O(\lg(m+2)).
\end{align*}
Here $v(4)>0$. The formula for $F$ gives the scaling identity,
continuity and unit slope jumps directly.

\smallskip\noindent
\emph{Top-down merging.}
A bar denotes linear interpolation between nonnegative integers.
The balanced split and the formula for $\E T$ give mean merge cost
$g(m)=m-2+2/(\lceil m/2\rceil+1)$, including $g(0)=g(1)=0$.
At depth $j$ the $2^j$ sizes are the two neighboring integers around
$m/2^j$, allowing zero-cost splits of singletons into a singleton and
an empty list and of empty lists into two empty lists. This follows by
induction since halving two consecutive integers produces sizes differing
by at most one. Consequently
\[
 \E M_m=\sum_{j\ge0}2^j\bar g(m/2^j),\qquad
 \Var M_m=\sum_{j\ge0}2^j\bar v(m/2^j).
\]
Define, for $u>0$,
\[
 F(u)=\sum_{j\ge0}2^j\bar g(u/2^j)
       +\sum_{\ell\ge1}2^{-\ell}\big(\bar g(2^\ell u)-2^\ell u\big).
\]
The first sum is locally finite and the second converges uniformly,
with absolute sum at most two. Reindexing gives the scaling identity.
For both variants, scaling from $[1,2]$ gives $F(u)=u\lg u+O(u)$,
which also proves continuity at zero.

On a compact interval in $(0,\infty)$ the one-sided slopes of the
$\ell$th correction are $O(2^{-2\ell})$ by the formula for $g$.
There are $O(2^\ell)$ breakpoints, so their total slope variation is
$O(2^{-\ell})$. We may therefore sum one-sided derivatives uniformly and
the atomic second derivative measures in total variation locally.
At positive integers $m$ the second difference of $g$ is
$8/((m+1)(m+3))$ for odd $m$ and $-8/((m+2)(m+4))$ for even $m$.
At $y=2^j r$ with odd $r$ the scaled arguments that are integers
are precisely $r,2r,4r,\ldots$. Hence
\begin{equation}\label{eq:jump}
 J(y)=\frac{8}{(r+1)(r+3)}
       -\sum_{\ell\ge1}\frac{8}{(2^\ell r+2)(2^\ell r+4)} .
\end{equation}
For $r\ge3$ the first term is at least $3/r^2$ and the sum is at most
$8/(3r^2)$. For $r=1$ the first two deductions total $1/2$, and the
remaining sum is at most $1/6$. This proves positivity, comparability
and convexity, with no other part of the second derivative.

Dividing the variance sum by $m$ and putting $\ell=p-j$ gives the limit
\[
 V(t)=\sum_{\ell\ge0}\frac{\bar v(2^\ell t)}{2^\ell t}.
\]
Indeed $\bar v$ vanishes on $[0,2]$, so negative indices vanish eventually
and the positive tail is uniformly geometric by boundedness. Thus $V$
is continuous with equal endpoint values and is positive since $v(m)>0$
for $m\ge3$. Finally, in either tree the sum of third absolute centered
moments is $O(m)$ over the $m-1$ merges. The positive variance limit and
independence give the normal limit by Lyapunov's theorem, with convergence
of second moments as required.
\end{proof}

By integration of the one-sided slopes, for $0\le w\le x$,
\begin{equation}\label{eq:kernel}
 F(x+w)+F(x-w)-2F(x)
 =\int_{(0,\infty)}\pos{w-\abs{x-y}}\,d\nu(y).
\end{equation}
For $w=x>0$ this follows by monotone convergence from below and
continuity at zero. On $[1/2,4]$ every top-down atom of reduced
denominator $2^j$ has mass comparable to $4^{-j}$ by \eqref{eq:jump}.

\begin{remark}
The queue profile above agrees with \cite[Theorem 1]{CHC}. At $m=2^p$
both merge trees are perfect, and $\E M_m/m-p\to-A<-1$.
The phase translate in \cite[eq.~(7)]{ILN} takes values at least $-1$,
since $1-z-2^{1-z}$ is concave on $[0,1]$ with both endpoint values
$-1$. The profile used here adds $1-A$ to this function at
$z=\{\lg m\}$.
\end{remark}
\section{Following the recursive sizes}\label{sec:chain}

Write $m_i$ for the size at depth $i$, starting with $m_0=n$. At an
active step put $m_{i+1}=R_i$, $w_i=|R_i-S_i|/2$ and
\[
 m_{i+1}=m_i/2-1/2+s_iw_i ,
\]
where $s_i$ is $+1$ for recursion on the larger side and $-1$ on the
smaller. Use $s$ at a tie. Keep the first terminal size and put
subsequent sizes and all inactive imbalances and costs of splits equal
to zero. The terminal sorting cost is counted separately. Write
$t_i=n2^{-i}$ and let $\mathcal F_i$ denote the history before step $i$.

\begin{lemma}\label{lem:split}
At an active size $m\to\infty$, conditionally on the pre-step history,
\[
 w/m^\gamma\ \longrightarrow\ |Z|/(2\sqrt d)
\]
in law and in all fixed positive moments, for a standard normal $Z$.
The sign tends in probability to $s$.
\end{lemma}

\begin{proof}
Represent the ranks by ordering $m$ independent uniform points on
$[0,1]$ with the first $k=2a+1$ sampled. Their median $U$ has the
$\operatorname{Beta}(a+1,a+1)$ law. Given $U$, the number below the
pivot is $a+\operatorname{Bin}(m-k,U)$, as in the split analysis
of~\cite[Sec.~9.2.1]{EWW}. The density of $2\sqrt k(U-1/2)$ is proportional to
$(1-z^2/k)^a$ on $|z|<\sqrt k$. The unnormalized densities tend to
$e^{-z^2/2}$ and for $k\ge3$ are bounded by $e^{-z^2/3}$.
Dominated convergence gives the normal limit and all moments.
The centered binomial term has conditional norm $O_r(\sqrt m)$
in every fixed $L^r$, $r\ge1$, by integrating the bounded-sum
inequality of Hoeffding~\cite{Hoeffding}. Subtracting $(m-1)/2$
therefore leaves $(m-k)(U-1/2)$ up to this error. Taking absolute
values proves the assertion since $k\sim dm^\beta$ and $\gamma>1/2$.
In particular $w/m\to0$ in probability. For $\alpha<1$ this ensures
the smaller side is used recursively with probability tending to one.
For $\alpha=1$ the larger side is used except at ties.
\end{proof}

\begin{lemma}\label{lem:track}
For each $h\ge1$ the following estimates hold uniformly when $t_i\ge1$:
\[
 \norm{m_i-t_i}_h+\norm{w_i}_h\le C_h t_i^\gamma .
\]
If $X_i$ vanishes at inactive steps and its conditional $L^2$ norm
given $\mathcal F_i$ is at most $C m_i^u$, $u>0$, then
\[
 \norm{\sum_{i\ge j}X_i}_2
 \le C_u'(\E m_j^{2u})^{1/2}\le C_u'' n^u\rho_{2u}^{j/2}
\]
for some $\rho_{2u}<1$. A uniform local $o(m_i^u)$ bound gives
$o(n^u)$ for the entire sum.
\end{lemma}

\begin{proof}
The conditional $L^h$ norm of $m_{i+1}-m_i/2$ is at most
$C(m_i^\gamma+1)$ by Lemma~\ref{lem:split}, including termination.
If $\norm{m_i-t_i}_h\le K t_i^\gamma$, then
$\norm{m_i^\gamma}_h\le\norm{m_i}_h^\gamma$ by Jensen's inequality.
Thus the next error has norm at most
\[
 t_i^\gamma\bigl(K/2+C((1+K)^\gamma+1)\bigr)
 \le K(t_i/2)^\gamma
\]
for large enough $K$, since $\gamma<1$. This proves the induction
and the same conditional moment estimate bounds $w_i$.

For each $r>0$, $\E[(R/m)^r\mid\mathcal F_i]\to2^{-r}$ at large
sizes. At any remaining positive size the next size is at most $m-1$.
Hence $\E[m_{i+1}^r\mid\mathcal F_i]\le\rho_r m_i^r$ with
$\rho_r<1$ uniformly. Iterating and summing the $L^2$ norms gives
the displayed tail bound. For a little-oh estimate, make the coefficient
arbitrarily small above a fixed size. Below it only a bounded number of
steps with bounded second moments remain.
\end{proof}

Let $N_i$ be the external cost at step $i$ minus its ordinary mean at
size $S_i$. Set
\[
 D_i=D(m_i,w_i),\qquad Q_n=\sum_iD_i,\qquad
 G_n=n^{-1/2}\sum_iN_i.
\]
Thus $Q_n$ is a function of the size chain alone.

\begin{lemma}\label{lem:decomp}
We have $0\le D_i\le C w_i$ and
\begin{equation}\label{eq:decomp}
 C_n-B(n)=\sqrt n\,G_n+Q_n+o_{L^2}(\sqrt n).
\end{equation}
Under the weaker toll hypothesis of Theorem~\ref{th:jump} the same
identity holds with error $o_{L^2}(n^\gamma)$.
\end{lemma}

\begin{proof}
Convexity gives the lower bound. For $w\le m/4$, rescale $m/2$ by
a power of two into $[1,2)$. The added linear term from scaling
cancels, and $F$ has bounded slopes on the resulting compact range.
For $w>m/4$, the estimate $F(u)=u\lg u+O(u)$ and bounded binary
entropy give $D(m,w)=O(m)=O(w)$.

Telescope $B$ along the chain, writing $L=\lambda d/(1-2^{-\beta})$.
At an active step the profile and partition terms are
$P_m+F(S)+B(R)-B(m)$. Replacing the two arguments of $F$ for
the children by $m/2\pm w$ shifts each by $1/2$, costing
$O(\lg(m+2))$ by scaling the slopes away from zero and using boundedness
near zero. Since $2F(m/2)=F(m)-m$, the result is
\[
 D(m,w)+L\{R^\beta-(m/2)^\beta\}
 +(P_m-m-\lambda d m^\beta)+O(\lg(m+2)).
\]
The power difference has conditional norm $O(m^{\beta/2})$ by
Lemma~\ref{lem:split} and the bounded ratio
$|z^\beta-2^{-\beta}|/|z-1/2|$ on $[0,1]$ with its removable
value filled in. The external mean error is logarithmic by
Lemma~\ref{lem:external}. Apply Lemma~\ref{lem:track} to these errors
and the toll remainder. The terminal cost minus its centering has
bounded second moment.
\end{proof}

\begin{lemma}\label{lem:noise}
Whenever $n/2^p\to t\in[1,2]$, we have
$G_n\xrightarrow{W_2}N(0,V(t))$. If a statistic of the size chain
converges weakly along the same sequence, the joint limit is the
product of its limit law and this normal law. Convergence of second
moments for the statistic gives joint convergence with second moments.
\end{lemma}

\begin{proof}
At each fixed depth $i$, $S_i/n\to2^{-i-1}$ in probability by
Lemma~\ref{lem:track} and the size recurrence. Thus
$S_i/2^{p-i-1}\to t$. Given the full chain, the characteristic function
of the first $j$ centered external costs divided by $\sqrt n$ factors.
By Lemma~\ref{lem:external} it converges in probability to that of
independent normals with variances $2^{-i-1}V(t)$ for $0\le i<j$.
The deterministic limit along every such size sequence gives the
random-size assertion by extraction of almost surely convergent
subsequences. The conditional characteristic function is bounded by
one, so its convergence is in $L^1$. We can multiply by the complex
exponential of any chain statistic before taking expectations, with
the same vanishing error.

Conditional variances divided by $n$ at fixed depths are bounded and
converge in probability to the stated constants. Conditional centering
and independence give the tail bound
\[
 \E\left[\left(n^{-1/2}\sum_{i\ge j}N_i\right)^2\right]
 \le (C/n)\E\sum_{i\ge j} S_i\le (C/n)\E m_j\le C\rho_1^j.
\]
Here empty or inactive external sizes are zero. Letting $j$ increase
proves the assertions, since the variances sum to $V(t)$ and mixed
moments with square-integrable chain statistics vanish by conditioning.
\end{proof}

\section{Splits near a fixed jump}
\begin{proof}[Proof of Theorem~\ref{th:jump}]
At each fixed depth $i$, put $e_{n,i}=(m_i-2^{p-i}t)/n^\gamma$.
On active steps
\[
 e_{n,i+1}=e_{n,i}/2+s_i w_i/n^\gamma-1/(2n^\gamma).
\]
By Lemma~\ref{lem:track}, $m_i/n\to2^{-i}$ in probability. Given the
past, the characteristic function of $w_i/n^\gamma$ therefore tends in
probability to that of $v_i$ by Lemma~\ref{lem:split}. Successive
conditioning from the last depth back gives independent innovations
in the limit. Thus at any fixed number of depths the offsets and
scaled imbalances converge jointly to $e_i,v_i$.

Rescale the arguments of $D_i$ by $2^{p-i-1}$ and use
\[
 F(t+z)=F(t)+F'_-(t)z+J(t)z_++o(|z|).
\]
The affine terms cancel. In units of $n^\gamma$ the offsets of the
three arguments before rescaling are $e_{n,i}/2\pm w_i/n^\gamma$
and $e_{n,i}/2$. The second difference of the positive part gives
exactly $(v_i-|e_i|/2)_+$ in the limit. The expansion is uniform
on bounded sets of scaled offsets, and the fourth moment bound in
Lemma~\ref{lem:track} with $D_i\le Cw_i$ gives uniform integrability
of the squares. The geometric tail bound of that lemma and
$\sum_i\norm{v_i}_2<\infty$ now give convergence of $Q_n/n^\gamma$
in $W_2$ to $J(t)K_s(x)$. Lemmas~\ref{lem:decomp} and~\ref{lem:noise}
complete the limit proof. The first summand of $K_s(x)$ has unbounded
support. Thus the sum is nonnegative and nondegenerate, which proves
the remaining claims by convergence of second moments.
\end{proof}

\section{An exact test for Gaussian fluctuations}\label{sec:criterion}

Fix $1\le t<2$, put $N=2^p$, $n=\lfloor Nt\rfloor$ and set
\[
 a=\gamma-\tfrac12,\qquad \kappa=a/b=(1-\beta)/\beta,\qquad
 M(u)=\nu([t-u,t+u]\cap[1/2,4]).
\]
Here $M$ measures slope changes, whereas $M_m$ denotes an external
comparison count. We first prove that the required condition for
either profile is simply
\begin{equation}\label{eq:mass}
 M(u)=o(u^\kappa)\qquad(u\downarrow0).
\end{equation}
At the root, a typical relative imbalance is of order $N^{-b}$
and the absolute imbalance divided by $\sqrt N$ has order $N^a$.
This accounts for the exponent $\kappa$.

\subsection{Sufficiency}
For $0\le i\le p$ put $T_i=N2^{-i}$ and
\[
 U_i=1+\frac{|m_i-tT_i|+2w_i}{T_i^\gamma}.
\]
These variables have uniformly bounded moments of every fixed positive
order by Lemma~\ref{lem:track}, since $|t_i-tT_i|\le1$ and
$T_i\le t_i<2T_i$. Put $u_i=U_iT_i^{-b}$.
After dividing the arguments of $D_i$ by $T_i/2$, the contributing
atoms in~\eqref{eq:kernel} are within $u_i$ of $t$. Their masses are
unchanged under this rescaling. Thus if $u_i\le1/4$, then
$D_i\le w_i M(u_i)$. At larger radii use $D_i\le Cw_i$ instead.
Since $\gamma-b\kappa=1/2$, we obtain
\[
 \frac{D_i}{\sqrt{T_i}}\le U_i^{1+\kappa} H_0(u_i),\qquad
 H_0(u)=
 \begin{cases}
   M(u)/u^\kappa,&0<u\le1/4,\\
   C/u^\kappa,&u>1/4 .
 \end{cases}
\]
Under~\eqref{eq:mass} this function is bounded and tends to zero at
zero. For each fixed depth $u_i\to0$ in probability, so the right
side tends to zero in $L^2$ by the higher moment bounds. Its norm
is bounded uniformly in $i,p$. Summing with the weights $2^{-i/2}$
shows that $\sum_{i=0}^p D_i=o_{L^2}(\sqrt N)$. The remaining sum has
bounded norm by Lemma~\ref{lem:track} from depth $p$, since $m_p$
has bounded second moment and $D_i=O(m_i)$. This proves sufficiency
by~\eqref{eq:decomp} and Lemma~\ref{lem:noise}, including the assertion
about the mean.

\subsection{Why a different centering cannot help}
Suppose~\eqref{eq:mass} fails. Define
$\theta_p=2^{ap}M(2^{-bp})$. Rounding arbitrary small radii up to the
next grid radius increases them by a factor at most $2^b$. Monotonicity
of $M$ therefore gives $\limsup_p\theta_p>0$. Fix $p_0$ large enough
that $2^{-bp_0}\le1/4$. There is a subsequence with
\[
 \theta_p\ge c_0>0,\qquad
 \max_{p_0\le q\le p}\theta_q\le C\theta_p,\qquad
 \theta_p\to\theta\in(0,\infty].
\]
Use successive records in the unbounded case and a subsequence tending
to the positive limsup otherwise. Rounding up again gives
\[
 M(u)\le C'\theta_p u^\kappa
 \qquad (2^{-bp}\le u\le 2^{-bp_0}).
\]
Since $u_i\ge2^{-bp}$, the preceding kernel argument bounds
$D_i/\sqrt{T_i}$ by $C''\theta_p U_i^{1+\kappa}$ for $i\le p$.
For $u_i>2^{-bp_0}$ this follows directly from $D_i\le C w_i$
and the positive lower bound for $\theta_p$. Hence
\[
 Y_p=\frac{Q_n}{\sqrt N\,\theta_p}
\]
has bounded second moment along the subsequence. Every atom counted
by $M(N^{-b})$ corresponds at the root to an atom within
$(N^\gamma+1)/2$ of $n/2$. By nonnegativity and~\eqref{eq:kernel},
\[
 Y_p\ge
 \frac{M(N^{-b})}{\sqrt N\,\theta_p}
 \left(w_0-\frac{N^\gamma+1}{2}\right)_+
 \ge (w_0/N^\gamma-1)_+ .
\]
Take a further subsequence with $Y_p$ converging weakly to $Y$.
By Lemma~\ref{lem:split} the right side converges to
$(t^\gamma|Z|/(2\sqrt d)-1)_+$. Stochastic domination passes to
weak limits, so $Y$ is nonnegative and has unbounded support.

On this subsequence
\begin{equation}\label{eq:subseq}
 \frac{C_n-B(n)}{\sqrt n}=G_n+\sqrt{N/n}\,\theta_p Y_p+o_{L^2}(1).
\end{equation}
Lemma~\ref{lem:noise} gives joint weak convergence of $(G_n,Y_p)$
to independent $(G,Y)$ with $G\sim N(0,V(t))$. For finite $\theta$
the limit in~\eqref{eq:subseq} is $G+\theta Y/\sqrt t$. If this were
Gaussian, division by the characteristic function of $G$ would force
$Y$ to be Gaussian or constant (a negative variance difference gives
modulus greater than one). Both are impossible. Any deterministic
translations preserving tightness are bounded along this subsequence,
so a further subsequence would still have a translated non-Gaussian limit.

For $\theta=\infty$, divide~\eqref{eq:subseq} by $\theta_p$ to
obtain the nondegenerate limit $Y/\sqrt t$. Tightness after deterministic
translation on the original scale would force the translated variables
divided by $\theta_p$ to tend to zero in probability. The divided
translations would be bounded and have a convergent subsequence,
contradicting nondegeneracy. This proves necessity even for weak
convergence with an arbitrary deterministic centering.

\subsection{From local mass to the dyadic grids}
\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
For queue merging, $M$ vanishes for small radii unless $t=1$, where
there is an atom. For top-down merging $\kappa=2/\tau$.
If~\eqref{eq:grid} fails, there are a fixed $K\ge1$ and infinitely
many $j$ with a grid point within $K2^{-\tau j}$ of $t$.
For large such $j$ its mass is at least $c4^{-j}$, including when
the denominator reduces. Taking $u=K2^{-\tau j}$ disproves
\eqref{eq:mass}.

Conversely, if~\eqref{eq:grid} holds, $t$ is not dyadic and $\tau>1$
since the distance is at most $2^{-j-1}$. Fix $K\ge1$. All sufficiently
high levels have distance greater than $K2^{-\tau j}$ and all earlier
levels miss a sufficiently small neighborhood of $t$. Hence at small
radius $u$ only levels $j\ge \lg(K/u)/\tau$ can contribute. Each has
at most $1+2^{j+1}u$ points in the interval, with mass at most
$C4^{-j}$ per point of reduced denominator $2^j$. Summing gives
\[
 M(u)\le C'\bigl((u/K)^{2/\tau}+u(u/K)^{1/\tau}\bigr).
\]
Divide by $u^{2/\tau}$, let $u\downarrow0$ and then let $K\to\infty$.
This proves~\eqref{eq:mass}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dimension}]
When $\tau\le1$ the distance bound above rules out~\eqref{eq:grid}
everywhere. For $\tau>1$ the exceptional set is the union over positive
integers $K$ of the sets approximated infinitely often within
$K2^{-\tau j}$ by grid points. For fixed $K$, $O_K(2^j)$ intervals
suffice at level $j$. For $s'>1/\tau$ the sum over levels of their
diameters to the power $s'$ converges. Covering by the tails gives
the dimension upper bound and Lebesgue measure zero.

For the matching lower bound apply the mass transference principle
of Beresnevich and Velani~\cite[Theorem~2]{BV} on the line.
Take balls of radii $2^{-\tau j}$ centered at
$2^{-j}\Z\cap[-j,j]$, enumerated by increasing level.
For $f(r)=r^{1/\tau}$, the ratio $f(r)/r$ is monotone and the enlarged
balls of radii $2^{-j}$ cover every bounded interval at every sufficiently
large level. The original limsup therefore has full Hausdorff
$f$-measure in every interval. This measure is infinite on nonempty
open intervals since $1/\tau<1$. Inside $(1,2)$ the limsup is contained
in the exceptional set, as required.
\end{proof}

\section{The transition near a power of two}\label{sec:window}

For queue merging, suppose that $n$ approaches a power of two in relative
terms but is many typical root imbalances away from it. The initial
splits then rarely cross a slope jump. At depth $i$ the deterministic
distance to the corresponding power is proportional to $t_i$, whereas
the typical imbalance has order $t_i^\gamma$. The two become comparable
at a depth that tends to infinity.

Let $p=p(n)$ be an integer and suppose that
\[
 \delta=\frac{|n-2^p|}{n}\longrightarrow0,\qquad
 \delta n^{\beta/2}\longrightarrow\infty .
\]
Define
\[
 T=\delta^{-2/\beta},\qquad j=\lfloor\lg(n/T)\rfloor,\qquad
 \rho_n=\frac{n}{2^j T},\qquad \xi_n=\frac{T^\gamma}{\sqrt n}.
\]
Thus $\delta T=T^\gamma$, $T\to\infty$, $T=o(n)$ and $j\to\infty$.
Pass to a subsequence on which $\varepsilon=\operatorname{sgn}(n-2^p)$
is fixed and $\rho_n\to\rho\in[1,2]$. For independent standard normal
variables $(Z_r)_{r\in\Z}$ put
\begin{equation}\label{eq:window-series}
 \begin{aligned}
 a_r&=\rho\,2^{-r}, & v_r&=\frac{a_r^\gamma}{2\sqrt d}|Z_r|,\\
 e_r&=\varepsilon a_r+s\sum_{q<r}2^{-(r-q-1)}v_q,
 & H&=\sum_{r\in\Z}\bigl(v_r-|e_r|/2\bigr)_+ .
 \end{aligned}
\end{equation}

\begin{theorem}\label{thm:window}
For queue merging under~\eqref{eq:toll}, the
series in \eqref{eq:window-series} converge in $L^2$. The law of $H$
is the same at $\rho=1$ and $\rho=2$. For $G$ normal with mean zero
and variance $\sigma_q^2$, independent of $H$, we have
\[
 \begin{aligned}
 \xi_n\to\xi<\infty &\quad\Longrightarrow\quad
 \frac{C_n-B(n)}{\sqrt n}\xrightarrow{W_2}G+\xi H,\\
 \xi_n\to\infty &\quad\Longrightarrow\quad
 \frac{C_n-B(n)}{T^\gamma}\xrightarrow{W_2}H .
 \end{aligned}
\]
The variable $H$ is nonnegative and has unbounded support. For
$0<\xi<\infty$ the first limit is non-Gaussian and
$\Var(C_n)/n\to\sigma_q^2+\xi^2\Var(H)$.
If $\xi_n\to0$, convergence to $G$ holds without restricting the sign
or the phase.
\end{theorem}

\begin{proof}
We first show that $Q_n/T^\gamma\xrightarrow{W_2}H$. The unit jumps
of the queue profile give
\[
 D_i=\sum_{\ell\in\Z}
 \bigl(w_i-|m_i/2-2^\ell|\bigr)_+ .
\]
For fixed $r\in\Z$ we have $t_{j+r}/T=\rho_n2^{-r}\to a_r$.
By Lemma~\ref{lem:track}, $m_{j+r}/T\to a_r$ in every fixed
$L^h$, $h\ge1$. In particular these steps are active with probability
tending to one. On every fixed finite range of $r$, the variables
$w_{j+r}/T^\gamma$ converge jointly to the independent $v_r$, and the
signs converge in probability to $s$. Indeed, by Lemma~\ref{lem:split}
the conditional characteristic function of each normalized imbalance
given the past converges in probability to the corresponding deterministic
limit. Successive conditioning, starting at the last depth in the range,
gives the product of these limits. The higher moment bounds in
Lemma~\ref{lem:track} ensure convergence of second moments.

For $i=j+r$ split the offset as
\[
 \frac{m_i-2^{p-i}}{T^\gamma}
 =\varepsilon\frac{t_i}{T}+\frac{m_i-t_i}{T^\gamma}.
\]
Iterate the size recurrence for $M$ steps, with $M$ fixed and
$n$ sufficiently large. The second term on the right equals
\[
 2^{-M}\frac{m_{i-M}-t_{i-M}}{T^\gamma}
 +\sum_{q=r-M}^{r-1}2^{-(r-q-1)}
        \frac{s_{j+q}w_{j+q}}{T^\gamma}
 +O(T^{-\gamma}).
\]
The bounded error before scaling includes the missing pivots and any
termination at bounded size, with inactive products taken as zero.
The first term has $L^2$ norm at most
$C2^{-M}(t_{i-M}/T)^\gamma=O_r(2^{-M(1-\gamma)})$.
The past series for $e_r$ has the same geometric tail bound by
summing the norms of its terms. Letting $M\to\infty$ proves joint
convergence of the offsets and imbalances on every fixed window to
$(e_r,v_r)$ there. With probability tending to one, the only power
that can contribute to $D_i$ is $2^{p-i-1}$, since all others are
at distance of order at least $T$ from $t_i/2$ for fixed $r$.
Consequently $D_{j+r}/T^\gamma$ converges on these windows to
$(v_r-|e_r|/2)_+$, jointly and with second moments by
$D_i\le Cw_i$ from Lemma~\ref{lem:decomp}.

For $i\le j$, the power closest to $t_i$ is $2^{p-i}$ for all
sufficiently large $n$. Hence $D_i>0$ requires
$\delta t_i\le |m_i-t_i|+2w_i$. Markov's inequality with the
$h$th moment from Lemma~\ref{lem:track}, then H\"older's inequality
with the fourth moment of $w_i$, give
\[
 \Pr(D_i>0)\le C_h(t_i/T)^{-h\beta/2},\qquad
 \norm{D_i/T^\gamma}_2\le C'_h(t_i/T)^{\gamma-h\beta/8}.
\]
Choose $h>8\gamma/\beta$. Since $t_i/T=\rho_n2^{j-i}$, the latter
bound is geometrically summable towards earlier depths.
For the later depths, the geometric tail estimate of
Lemma~\ref{lem:track} applied from depth $j+M$ gives
\[
 \norm{\sum_{i\ge j+M}D_i}_2
 \le C\norm{m_{j+M}}_{2\gamma}^{\gamma}
 \le C'(T2^{-M})^\gamma
\]
for each fixed $M$ and sufficiently large $n$, with constants independent
of $M$. Here $t_{j+M}\ge1$ eventually.
Taking limits on finite windows transfers both tail estimates to the
limiting summands. Thus their sum converges in $L^2$, and the triangle
inequality for $W_2$ gives the claimed convergence of $Q_n/T^\gamma$
by first letting $n$ and then $M$ tend to infinity.

The normalized split sum is a function of the size chain. Because
$n/2^p\to1$, Lemma~\ref{lem:noise} gives joint convergence with
second moments of $(G_n,Q_n/T^\gamma)$ to the independent pair $(G,H)$.
Both scaling conclusions now follow from Lemma~\ref{lem:decomp}.
At $\rho=2$ shifting every index by one gives the law at $\rho=1$.
For $\xi_n\to0$ the subsequence restrictions can be dropped by compactness,
since every subsequence has a further one with the same limit $G$.

Finally $H\ge(v_0-|e_0|/2)_+$, where $v_0$ has unbounded support
independently of the almost surely finite $e_0$. Thus $0<\Var(H)<\infty$.
For $\xi>0$, if $G+\xi H$ were Gaussian, division of its characteristic
function by that of $G$ would make $\xi H$ a Gaussian of positive
variance, contradicting nonnegativity.
\end{proof}

The balance $\xi_n\asymp1$ occurs at
$\delta\asymp n^{-\beta/(2(2-\beta))}$. For square-root sampling
the root imbalance has order $n^{3/4}$, yet the transition to Gaussian
fluctuations occurs at distance of order $n^{5/6}$ from a power of two.
\section{Further questions}
For top-down merging, the local mass test detects when the split
contribution vanishes on the square-root scale. At a nondyadic
exceptional mantissa it leaves open the classification of subsequential
laws of that contribution. For queue merging it would be useful to
decide when different interior values of $\rho$ in
Theorem~\ref{thm:window} give different laws. Both questions concern
the location of slope changes relative to the successive split sizes.

\appendix
\section{Including the comparisons for median selection}\label{sec:selector}

For completeness we give a version of nested sampling as in Floyd
and Rivest~\cite[Sec.~2.3]{FR} and Kiwiel~\cite[Algorithm~2.1,
Theorem~5.1 and Remark~5.2(c)]{Kiwiel}. The latter already discusses
sorting the retained groups and gives upper bounds of the relevant
order. We need two-sided control in conditional root mean square.
We describe the comparison schedule explicitly for this purpose.

\begin{proposition}
With $k$ an odd rounding of $dm^\beta$ within a bounded error above
a sufficiently large cutoff, one can partition about the median of
the sample with
\[
 P_m=m+k/2+O_{L^2}(\sqrt k\,(\ln k)^{3/2})
\]
uniformly conditional on the pre-step history. In particular
\eqref{eq:toll} holds with $\lambda=1/2$.
\end{proposition}

\begin{proof}
Use fresh randomness to order the sampled keys uniformly. Consider prefixes with
sizes $\lfloor k/2^r\rfloor$ in increasing order, starting with the
smallest such size at least $C\ln k$, and ending at $k$. Consecutive
sizes $l,l'$ satisfy $2l\le l'\le2l+1$. For each nonfinal prefix
keep a bracket with endpoint ranks
\[
 \left\lfloor l/2-A_0\sqrt{l\ln k}\right\rfloor,\qquad
 \left\lceil l/2+A_0\sqrt{l\ln k}\right\rceil .
\]
Take $C$ large in terms of $A_0$ so that the ranks are internal.
Sort the first prefix. On extension, compare every new key first to
the upper endpoint, then to the lower one only if below the upper one.
Sort the keys in the old closed bracket, including the new keys in it.
Retain the counts and membership of both outside groups. These counts
locate the next bracket ranks, or at the last step the median rank.
If any required rank is outside the old bracket, sort the entire sample
and finish. All sorts use $O(u\ln(u+1))$ comparisons on $u$ keys.

Condition on the pre-step history and the unordered sample. For an endpoint of rank $a$ in
a prefix of length $l$, its rank in the next prefix is
\[
 a l'/l+O(B_0\sqrt{l'\ln k})
\]
simultaneously at all stages except with probability $O(k^{-4})$.
Indeed, conditional on the unordered next prefix, the old positions
are a uniform $l$-subset of its ranks. Count them among the first
$\lfloor a l'/l\pm B_0\sqrt{l'\ln k}\rfloor$ ranks. The expectations
differ from $a$ in opposite directions by at least
$(B_0/\sqrt3)\sqrt{l\ln k}-1$. Hoeffding's sampling-without-replacement
bound~\cite[Theorem~1 and Sec.~6]{Hoeffding} gives an error at most
$2\exp(-2((B_0/\sqrt3)\sqrt{l\ln k}-1)^2/l)$ per endpoint for large
$k$. Use the true prefix ranks independently of whether the algorithm
has fallen back, and take a union bound. Choose $B_0$ sufficiently
large, then $A_0(\sqrt2-1)>2B_0$, then $C$ large enough to keep all
test ranks internal. The rank error above is at most
$B_0\sqrt{l'\ln k}+1$ on the good event.

On that event the old endpoints enclose the next required ranks,
since the old half-width expressed in new ranks is at least
$A_0\sqrt2\sqrt{l'\ln k}$. The group sorted on extension has size
$O(\sqrt{l'\ln k})$. The number of second tests is exactly the increase
in the rank of the old upper endpoint, hence
$(l'-l)/2+O(\sqrt{l'\ln k})$. The first prefix has length at most $2C\ln k+1$. Summing over the geometric prefix sizes,
including the first sort, gives $3k/2+O(\sqrt k\,(\ln k)^{3/2})$
comparisons. On failure the whole procedure costs $O(k\ln k)$, so
the same error order holds in conditional $L^2$. All sample keys have
been classified relative to the median, leaving $m-k$ comparisons
for the others. Finally $\sqrt k\,(\ln k)^{3/2}=o(\sqrt m)$ for
every fixed $\beta<1$.
\end{proof}

\paragraph{AI assistance.}
OpenAI Codex generated the mathematical arguments and manuscript text,
assisted with literature searches, and carried out internal AI reviews.
The contributor reports no human verification of the mathematical
contributions.


\begin{thebibliography}{99}

\bibitem{BV}
V.~Beresnevich and S.~Velani.
A mass transference principle and the Duffin--Schaeffer conjecture for Hausdorff measures.
\emph{Annals of Mathematics} (2) \textbf{164}(3), 971--992 (2006).
\href{https://doi.org/10.4007/annals.2006.164.971}{\nolinkurl{doi:10.4007/annals.2006.164.971}}.

\bibitem{CHC}
W.-M. Chen, H.-K. Hwang and G.-H. Chen.
The cost distribution of Queue-Mergesort, optimal mergesorts, and power-of-2 rules.
\emph{Journal of Algorithms} \textbf{30}(2), 423--448 (1999).
\href{https://doi.org/10.1006/jagm.1998.0986}{\nolinkurl{doi:10.1006/jagm.1998.0986}}.

\bibitem{Quick}
S.~Edelkamp and A.~Wei\ss.
QuickXsort: Efficient sorting with $n\log n-1.399n+o(n)$ comparisons on average.
In \emph{Computer Science -- Theory and Applications} (CSR 2014),
Lecture Notes in Computer Science \textbf{8476}, 139--152. Springer (2014).
\href{https://doi.org/10.1007/978-3-319-06686-8_11}{\nolinkurl{doi:10.1007/978-3-319-06686-8_11}}.

\bibitem{EWW}
S.~Edelkamp, A.~Wei\ss{} and S.~Wild.
QuickXsort: A fast sorting scheme in theory and practice.
\emph{Algorithmica} \textbf{82}(3), 509--588 (2020).
\href{https://doi.org/10.1007/s00453-019-00634-0}{\nolinkurl{doi:10.1007/s00453-019-00634-0}}.

\bibitem{FG}
P.~Flajolet and M.~Golin.
Mellin transforms and asymptotics: The mergesort recurrence.
\emph{Acta Informatica} \textbf{31}(7), 673--696 (1994).
\href{https://doi.org/10.1007/BF01177551}{\nolinkurl{doi:10.1007/BF01177551}}.

\bibitem{FR}
R.~W. Floyd and R.~L. Rivest.
Expected time bounds for selection.
\emph{Communications of the ACM} \textbf{18}(3), 165--172 (1975).
\href{https://doi.org/10.1145/360680.360691}{\nolinkurl{doi:10.1145/360680.360691}}.

\bibitem{GS}
M.~J. Golin and R.~Sedgewick.
Queue-mergesort.
\emph{Information Processing Letters} \textbf{48}(5), 253--259 (1993).
\href{https://doi.org/10.1016/0020-0190(93)90088-Q}{\nolinkurl{doi:10.1016/0020-0190(93)90088-Q}}.

\bibitem{Hoeffding}
W.~Hoeffding.
Probability inequalities for sums of bounded random variables.
\emph{Journal of the American Statistical Association} \textbf{58}(301), 13--30 (1963).
\href{https://doi.org/10.1080/01621459.1963.10500830}{\nolinkurl{doi:10.1080/01621459.1963.10500830}}.

\bibitem{Hwang96}
H.-K. Hwang.
Limit theorems for mergesort.
\emph{Random Structures \& Algorithms} \textbf{8}(4), 319--336 (1996).
\href{https://doi.org/10.1002/(SICI)1098-2418(199607)8:4\%3C319::AID-RSA3\%3E3.0.CO;2-0}{\nolinkurl{doi:10.1002/(SICI)1098-2418(199607)8:4<319::AID-RSA3>3.0.CO;2-0}}.

\bibitem{Hwang98}
H.-K. Hwang.
Asymptotic expansions of the mergesort recurrences.
\emph{Acta Informatica} \textbf{35}(11), 911--919 (1998).
\href{https://doi.org/10.1007/s002360050147}{\nolinkurl{doi:10.1007/s002360050147}}.

\bibitem{HJT}
H.-K. Hwang, S.~Janson and T.-H. Tsai.
Exact and asymptotic solutions of a divide-and-conquer recurrence dividing at half:
Theory and applications.
\emph{ACM Transactions on Algorithms} \textbf{13}(4), 47:1--47:43 (2017).
\href{https://doi.org/10.1145/3127585}{\nolinkurl{doi:10.1145/3127585}}.

\bibitem{ILN}
J.~Ischebeck, F.~Lesny and R.~Neininger.
A distributional analysis of QuickXsort for Mergesort.
In \emph{37th International Conference on Probabilistic, Combinatorial and
Asymptotic Methods for the Analysis of Algorithms} (AofA 2026),
LIPIcs \textbf{381}, 22:1--22:14. Schloss Dagstuhl (2026).
\href{https://doi.org/10.4230/LIPIcs.AofA.2026.22}{\nolinkurl{doi:10.4230/LIPIcs.AofA.2026.22}}.

\bibitem{Kiwiel}
K.~C. Kiwiel.
Improved randomized selection.
\href{https://arxiv.org/abs/cs/0402005v1}{\nolinkurl{arXiv:cs/0402005v1}} (2004).

\end{thebibliography}
\end{document}